\documentclass[11pt,a4paper]{article}
\usepackage[left=23mm,right=23mm,top=23mm,bottom=22mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs,xcolor,fancyhdr}
\definecolor{ink}{HTML}{14314E}
\definecolor{link}{HTML}{006862}
\usepackage[colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,pdfauthor={Daniel Cahill},pdftitle={Maximal lattice sections}]{hyperref}
\newtheorem{theorem}{Theorem}

\newcommand{\R}{\mathbb R}

\title{\color{ink}\bfseries A non-quasi-polynomial count of maximal lattice sections}
\author{Daniel Cahill\\\small Independent researcher\\\small \href{https://orcid.org/0009-0009-0829-9389}{ORCID: 0009-0009-0829-9389}\\\small \href{https://daniel-cahill.drakokorian.chatgpt.site/}{Research portfolio}}
\date{2 January 2027}
\begin{document}
\maketitle
\begin{abstract}
The first version gave an integral four-dimensional polytope whose number of maximally populated real affine three-dimensional sections is one or two for each integer dilation factor at least two, with unbounded but nonperiodic ties. This revision determines every tie: exactly two disjoint affine Pell recurrences, with seeds $(1,0)$ and $(36037,6820)$, exhaust the admissible pairs. The number of tie dilations through $X$ is $\log X/\log(1520+273\sqrt{31})+O(1)$. Moreover, adjoining a box $[0,2]^{d-4}$ gives a full-dimensional integral example with exactly the same section-count function in every dimension $d\ge4$, for arbitrary real affine codimension-one sections. Both conventions concerning full-dimensional intersections are covered. The original and revised results are formally verified in Lean 4.
\end{abstract}

\section{An integral example}
Averkov, Brose, De Loera, Lopez-Campos and Torres \cite[Conjecture 4.8]{ab} ask whether the number of maximally populated $\ell$-sections of the integer dilates of a full-dimensional lattice polytope in $\R^d$ is eventually quasi-polynomial of degree $d-\ell$, for $2\le\ell\le d-1$. Here population means the number of lattice points. The first version of this paper~\cite{v1} gave a counterexample for $(d,\ell)=(4,3)$. We retain that proof and extend it below to every codimension-one case with $d\ge4$.

\begin{theorem}\label{base}
Let $P$ consist of the real points $(x,y,z,t)$ satisfying
\[
 0\le t\le1,\quad 0\le x\le3+t,\quad 0\le y\le4+t,\quad 0\le z\le2-t.
\]
Let $D(k)$ count the distinct three-dimensional sections of $kP$ attaining the largest lattice-point count. For every integer $k\ge2$,
\[
 D(k)=1+\mathbf1_{\{\exists j\in\{0,\ldots,k-1\}:\ (10k+6j+5)^2=124k^2+88k+13\}}.
\]
The value two occurs infinitely often and $D$ is not eventually periodic.
\end{theorem}

The polytope is the convex hull of its endpoint boxes. At fixed $t$ one can take the same fractional side coordinates $x/(3+t),y/(4+t),z/(2-t)$ in both boxes and interpolate with weights $1-t,t$. Each endpoint box is the convex hull of its eight corners by successive interpolation in the three coordinates. Conversely the inequalities are convex and contain the corners. The corners are integral, and $P$ contains the origin and all four standard unit vectors.

\section{All real affine sections}
Let $A$ be any real affine three-plane. If its direction space contains the first three coordinate axes then it is horizontal by dimension. Otherwise choose a missing axis. Projection forgetting that coordinate is injective on $A$, since two points mapping to the same image would differ by a multiple of that axis. In $kP$ the four coordinate bounds are $4k,5k,2k,k$, with lower endpoints zero. Whichever of the first three coordinates is forgotten, the population is at most $(4k+1)(5k+1)(k+1)$. The horizontal slice at zero exceeds this by
\[
 (3k+1)(4k+1)(2k+1)-(4k+1)(5k+1)(k+1)=(4k+1)k(k-1)>0.
\]
Thus every maximizer is horizontal and contains a lattice point. Its height must be an integer $0\le j\le k$. Each such slice is a box, full-dimensional in its plane since it contains the point $(0,0,0,j)$ and its translates by each of the first three unit vectors. Different heights give distinct sections. The count is unchanged if one also admits cuts where the intersection has smaller dimension.

The population is $F_k(j)=(3k+j+1)(4k+j+1)(2k-j+1)$. Direct expansion gives
\[
 12\big(F_k(j+1)-F_k(j)\big)=124k^2+88k+13-(10k+6j+5)^2.
\]
The differences decrease strictly. If two indices $i<j$ maximize, the difference at $i$ is nonpositive and that at $j-1$ nonnegative. Hence $i=j-1$ and the difference there is zero. Conversely a zero difference gives precisely the two adjacent maxima, including at the endpoints. This proves the formula.

\section{An explicit recurrence for ties}
Call $(k,j)$ a tie pair if $0\le j<k$ and the square identity in the theorem holds. We allow $k=1$ here solely to start the recurrence. With $W=62k+22$ and $V=10k+6j+5$, the identity reads $W^2-31V^2=81$. The unit $1520+273\sqrt{31}$ has norm one. Multiplying $W+V\sqrt{31}$ by the square of this unit and rewriting in the original coordinates gives
\begin{align*}
 k'&=8770399 k+2489760 j+3714438,\\
 j'&=1659840 k+471199 j+702975 .
\end{align*}
Equivalently, substitution leaves the difference of the two sides of the square identity unchanged. The coefficients give $k'>k$ and $0\le j'<k'$ directly. Starting at $(1,0)$ gives $(12484837,2362815)$ and then arbitrarily large tie pairs.

\section{An integer separation bound}
Suppose both $k$ and $k+L$ admit ties, with $L>0$. Denote the two corresponding norm solutions by $(W,V)$ and $(X,Y)$. We have $X-W=62L$ and $Y>V>k$. Subtracting the norm equations after multiplying by $X^2$ and $W^2$, respectively, gives
\[
 31(WY-XV)(WY+XV)=81(X-W)(X+W).
\]
The right side is positive, so the integer $WY-XV$ is at least one. Also $WY+XV\ge (X+W)V$. Cancelling the positive factor $X+W$ yields
\[
 31k<31V\le81\cdot62L,\qquad k<162L.
\]
A period $L$ on any tail is therefore impossible, since ties occur at arbitrarily large $k$.

Suppose that eventually $D(k)=p_{k\bmod L}(k)$ with $L\ge1$ and real polynomials $p_r$. On every residue class the polynomial $(p_r-1)(p_r-2)$ vanishes infinitely often, so it is zero identically. Thus each $p_r$ is constant, contradicting the absence of an eventual period. This disproves the conjecture even without a degree constraint.

\section{The complete tie locus}
Define $T$ to be the affine transformation of Section 3 and write
$\gamma=1520+273\sqrt{31}$ and $\beta=\gamma^2=4620799+829920\sqrt{31}$.
The preceding proof established an infinite chain from $(1,0)$; that one chain is not exhaustive.

\begin{theorem}\label{classification}
For integers $k\ge1$ and $0\le j<k$, the tie identity of Theorem~\ref{base} holds if and only if
\[
(k,j)=T^m(1,0)\quad\text{or}\quad(k,j)=T^m(36037,6820),\qquad m\ge0.
\]
All the represented pairs, and their first coordinates, are distinct across the two chains. For all real $X\ge2$ the count of integer tie dilations $2\le k\le X$ is
\[
\frac{\log X}{\log(1520+273\sqrt{31})}+O(1),
\]
with an error bounded uniformly in $X$.
\end{theorem}
\begin{proof}
Put $W=62k+22$ and $V=10k+6j+5$ as before. The tie identity is equivalent to $W^2-31V^2=81$. If $k\ge1$, $V>0$, and the norm identity holds, the two differences
\begin{align*}
124k^2+88k+13-(10k+5)^2&=12(2k+1)(k-1),\\
(16k-1)^2-(124k^2+88k+13)&=12(11k+1)(k-1)
\end{align*}
are nonnegative. Taking the nonnegative square comparison gives $10k+5\le V\le16k-1$, so $0\le j<k$ automatically.

Let $M_{a,b}(W,V)=(aW+31bV,bW+aV)$, for an integer unit $a^2-31b^2=1$. The inverse is $M_{a,-b}$. The square unit $a=4620799$, $b=829920$ induces $T$, whose exact integer inverse is
\begin{align*}
 k'&=471199k-2489760j-435162,\\
 j'&=-1659840k+8770399j+1532895.
\end{align*}
Thus both directions preserve the integral affine lattice in the original coordinates. For $a>1$, $b>0$, $W>0$, $V\ge0$, norm $81$, inverse $W'=aW-31bV$ is positive, since
\[
 (aW)^2-(31bV)^2=31V^2+81a^2>0.
\]
The inverse $V'=aV-bW$ is positive exactly when $V>9b$, since
\[
 (aV)^2-(bW)^2=V^2-(9b)^2.
\]
When $V>0$, it is also strictly less than $V$, by the square difference
$(bW)^2-((a-1)V)^2=81b^2+2(a-1)V^2>0$.

If a tie has $V>7469280=9\cdot829920$, apply $T^{-1}$. Positivity of $W'$ implies the decoded integer $k'\ge0$; if $k'=0$, then $W'=22$ and $V'^2=13$, impossible in integers. Therefore $k'\ge1$, and the comparison above gives the admissible $j'$ automatically. Descent strictly decreases positive integer $V$, so it terminates. Every forward step from a tie has $V>7469280$, since the original $W\ge9$ and $V>0$; hence terminal seeds cannot be forward successors.

To enumerate terminal pairs without a large search, use the smaller unit $(1520,273)$. If $V\le2457=9\cdot273$, it is already small. Otherwise its inverse with the smaller unit has $W'>0$ and $V'>0$. If $V'>2457$ then the norm implies $W'>13680=9\cdot1520$. Consequently the original $V=273W'+1520V'>7469280$, impossible. Every terminal norm pair is thus one small pair or its once-forward image under the smaller unit. The exact finite check for $0\le y\le2457$ finds the six positive-$W$ norm pairs in the left column. Their images under $M_{1520,273}$ are on the right:
\begin{center}
\begin{tabular}{rr@{\qquad}rr}\toprule
$W$&$V$&new $W$&new $V$\\\midrule
9&0&13680&2457\\
40&7&120041&21560\\
84&15&254625&45732\\
735&132&2234316&401295\\
1559&280&4739320&851207\\
13680&2457&41587191&7469280\\\bottomrule
\end{tabular}
\end{center}
For each row of the finite check, the candidate integer square root $w$ is proved by the inequalities $w^2\le81+31y^2<(w+1)^2$, after which exact equality is tested. The Lean proof checks all 2458 such rows in 77 contiguous blocks by kernel reduction on the literal square inequalities. No external integer-root computation is taken as an oracle. Of the twelve listed entries, only $(84,15)$ and $(2234316,401295)$ have the required congruence $W\equiv22\pmod{62}$ and decode to the two stated valid seeds.

The inverse descent is unique, and the forward map is invertible. Every seed produces an infinite chain, with $k$ strictly increasing; two chains cannot intersect because cancelling earlier steps would equate a terminal seed with a forward successor. Two distinct pairs cannot share $k$ because the norm equation fixes positive $V$ uniquely and hence fixes $j$. This proves the classification.

For one of the seeds write $\alpha=W_0+\sqrt{31}V_0>0$. By the unit action and norm identity,
\[
 k_m+\frac{11}{31}=A\beta^m+B\beta^{-m},\qquad
 A=\frac{\alpha}{124}>0,\quad B=\frac{81}{124\alpha}>0.
\]
It lies between $A\beta^m$ and $(A+B)\beta^m$. For a real cutoff $X$, the number of terms is therefore $\log X/\log\beta+O(1)$: the last successful and first failed index give the two bounds by taking logarithms. A chain with no successful index has count zero and satisfies the same bounded-error estimate; the finite initial range is included. The two chains contribute additively, with exactly the seed $k=1$ excluded. As $\log\beta=2\log\gamma$, the coefficient is $2/\log\beta=1/\log\gamma$. The error for real cutoffs is also uniform, since replacing $X\ge2$ by $\lfloor X\rfloor$ changes its logarithm by at most $\log2$.
\end{proof}

\section{Every dimension in codimension one}
\begin{theorem}\label{dim}
For every integer $d\ge4$, the polytope $P_d=P\times[0,2]^{d-4}$ is full-dimensional and integral. For each integer $k\ge2$, all real affine $(d-1)$-planes giving maximal lattice-point populations in $kP_d$ are horizontal, i.e. have constant $t$. The number of distinct maximizing sections is exactly $D(k)$ of Theorem~\ref{base}, under both section conventions. In particular it is not eventually quasi-polynomial of any degree, and its ties are exactly the dilations of Theorem~\ref{classification}.
\end{theorem}
\begin{proof}
Write $r=d-4$. The product of convex hulls of finite sets is the hull of their pairs: combine two representations with the products of their nonnegative weights. Thus the product of $P$ with the box is integral; it contains the origin and all $d$ coordinate unit vectors, so is full-dimensional. In $kP_d$, the extra coordinates lie in $[0,2k]$, and a horizontal slice at integer height $j$ has population $F_k(j)(2k+1)^r$.

A real affine $(d-1)$-plane is horizontal if its direction contains the $d-1$ non-$t$ coordinate axes, because these span the kernel of the $t$ coordinate. Otherwise a missing non-$t$ axis gives an injective projection on the plane by forgetting that coordinate. The coordinate bounds on $kP_d$ are $4k,5k,2k,k$, with $r$ extra bounds $2k$. If a missing axis is one of $x,y,z$, the count is at most
$(4k+1)(5k+1)(k+1)(2k+1)^r$, as in the dimension-four comparison. If it is an extra axis, the remaining $z$ and $r-1$ extra bounds give exactly the same upper expression. Irrespective of rationality of the plane, the injection bounds the lattice population. The height-zero horizontal slice exceeds that bound by
\[
(4k+1)(2k+1)^r k(k-1)>0.
\]
It follows that every maximizing plane is horizontal and contains a lattice point, so its height is an integer between zero and $k$. Each horizontal slice contains its base point and each non-$t$ coordinate unit translation of that point, hence is full-dimensional in its plane. Distinct heights give distinct nonempty sections. Since the factor $(2k+1)^r$ is independent of height and positive, the maximizing heights are precisely those in the original dimension-four example. The exact section count and both conventions follow, with the non-quasi-polynomial conclusion of Section 4.
\end{proof}

\section{Formal verification and attribution}
The earlier four-dimensional example and proof remain credited to version 1~\cite{v1}; its six proof modules and root are retained byte-for-byte. The new Lean modules prove the norm-preserving transformations, complete unique two-seed classification, finite floor-square-root base checker, finite image counting and uniform real-log error, product polytope and full dimension, arbitrary affine projection and all-dimensional population. The exact main new endpoints, in the namespace \texttt{LS2}, are\par\noindent
\texttt{tie\_classification}, \texttt{Tie\_iff\_seq},
\texttt{exact\_log\_law}, \texttt{exact\_real\_log\_law},\par\noindent
\texttt{all\_dim\_maximal\_plane}, \texttt{all\_dim\_maximizers},\par\noindent
\texttt{all\_dim\_same\_count}, \texttt{all\_dim\_counterexample}.
The previous endpoint\par\noindent\texttt{Sections.conjecture\_4\_8\_false}\par\noindent remains available. The project is pinned to Lean 4.19.0 and Mathlib commit\par\noindent
\texttt{c44e0c8ee63ca166450922a373c7409c5d26b00b}.
The source-only project comprises 18 proof and aggregate modules and two audit modules. A clean trust-zero build checks all 20 modules. All 405 distinct named declarations in the two audits depend on standard Lean axioms only or are axiom-free; the main endpoints listed above use only propext, Classical.choice and Quot.sound. The exact source and actual build and audit logs are included with a clean replay command. Generalized Pell reduction by a norm-one unit and finite fundamental-range enumeration are classical, not a new general method. Our new results are the exact congruence-constrained two-chain classification and its counting law, together with the specified all-dimensional product extension. Priority checks are bounded, not a guarantee of absolute first priority.

Daniel Cahill directed the research. Substantial OpenAI ChatGPT/Codex assistance was used in proof development, formalization, verification and writing. The author takes responsibility for the statements. Formal verification and independent computational/mathematical checking do not constitute independent human peer review.

\small
\raggedright

\end{document}